\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Recovering Shapley values from averages by coalition size},pdfauthor={Eren Ercan}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\newcommand{\R}{\mathbb{R}}

\newcommand{\ind}{\mathbf{1}}

\definecolor{sea}{HTML}{075E76}
\definecolor{rust}{HTML}{A33D21}
\definecolor{mist}{HTML}{E8F2F3}
\definecolor{ash}{HTML}{46525E}
\tikzset{flow/.style={-{Stealth[length=2mm]},thick,sea},hot/.style={very thick,rust},cool/.style={very thick,sea},
pt/.style={circle,fill=sea,inner sep=2.2pt},markpt/.style={circle,fill=rust,inner sep=2.3pt},
tag/.style={draw=sea,fill=mist,rounded corners=2pt,inner sep=4pt},every node/.style={font=\small}}
\title[Recovering Shapley values]{Recovering Shapley values from averages by coalition size}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{1 January 2027, revised 2 January 2027}
\begin{document}
\begin{abstract}
For a submodular function with given averages on each cardinality layer, we determine the minimum worst-case number of deterministic value queries needed to recover the Shapley vector. Even with any collection of whole layers known in advance, in the worst case recovering this vector costs as many queries as recovering the entire function. Each zero of the mean curvature joins neighbouring layers into a common modular component. The resulting decomposition also gives stability and identification criteria from singletons.
\end{abstract}
\maketitle
\vspace{-1.45em}
\tableofcontents
\vspace{-1.65em}
\begin{center}
\small
\renewcommand{\arraystretch}{1.06}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
\textbf{Result}&\textbf{Scope}&\textbf{Proof}\\
\midrule
\hyperref[thm:C]{Theorem C} & Classification of the affine hull at every concave profile & \hyperref[pf:C]{p.~\pageref*{pf:C}}\\
\hyperref[thm:D]{Theorem D} & Sharp adaptive query count for every set of known layers & \hyperref[pf:D]{p.~\pageref*{pf:D}}\\
\hyperref[thm:A]{Theorem A} & Exchange bounds and Shapley identification & \hyperref[pf:A]{p.~\pageref*{pf:A}}\\
\hyperref[thm:B]{Theorem B} & A three-layer criterion for nonadditivity on a prescribed slice & \hyperref[pf:B]{p.~\pageref*{pf:B}}\\
\bottomrule
\end{tabularx}
\end{center}
\section{Introduction}
Do average training values at each size determine Shapley attribution \cite{h}? Two pairs of faces constrain every exchange.
\begingroup
\setlength{\intextsep}{8pt}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round]
\foreach \x/\u in {0/{S},3/{S+i},6/{S+j},9/{S+i+j}}{
 \node[tag] (b\x) at (\x,0){$\u$};
 \node[tag] (t\x) at (\x,2){$\u+k$};
 \draw[flow] (b\x)--(t\x);}
\draw[cool] (b0)--(b3) (b6)--(b9) (t0)--(t3) (t6)--(t9);
\draw[hot,dashed] (b0) to[bend right=22] (b6) (t0) to[bend left=22] (t6);
\draw[hot,dashed] (b3) to[bend right=22] (b9) (t3) to[bend left=22] (t9);
\node[fill=white] at (4.5,1){$i\leftrightarrow j$};
\end{tikzpicture}
\caption{The change of the middle exchange is a difference of slacks on either pair of faces.}\label{fig:key}
\end{figure}
\endgroup
\section{Two bounds on an exchange}
Let $h_j$ be the mean of $f:2^{[n]}\to\R$ at size $j$. Write $c_j=2h_j-h_{j-1}-h_{j+1}$ for $1\le j<n$. The proof compares two pairs of faces of one Boolean cube.

Submodularity says
\[
 D_{ab}(S)=f(S+a)+f(S+b)-f(S)-f(S+a+b)\ge0
\]
for distinct $a,b$ outside $S$, with $+$ denoting adjunction. Averaging at size $j-1$ gives $c_j$.
Set $g(S)=f(S+i)-f(S+j)$ for fixed $i\ne j$ outside $S$. Let $M_t=\binom n2\binom{n-2}{t-1}c_t$.
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:A}
For $|S|=s$ and $k\notin S\cup\{i,j\}$,
\[
 |g(S+k)-g(S)|\le\min(M_{s+1},M_{s+2}).
\]
Consequently on each size $r$ the deviation of $f(A)$ from
\[
 h_r+\sum_{i\in A}(f(\{i\})-h_1)
\]
is at most $\min(r,n-r)\sum_{s=0}^{r-2}\min(M_{s+1},M_{s+2})$ for $1\le r<n$. With isolated positive curvatures the display holds precisely on every layer, and the Shapley value of $i$ is $f(\{i\})-h_1+(h_n-h_0)/n$.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:A}
Subtracting the two vertical differences in Figure~\ref{fig:key} gives
\[
 g(S)-g(S+k)=D_{ik}(S)-D_{jk}(S)
 =D_{ik}(S+j)-D_{jk}(S+i).
\]
The sum of all slacks at size $t-1$ is $M_t$, with each term nonnegative. This proves the bound. Telescope from the empty background. After subtracting the proposed function, each exchange changes the residual by at most the indicated sum. Two $r$-sets differ by at most $\min(r,n-r)$ exchanges and the residual has mean zero. The extreme layers hold identically. With no adjacent positive curvatures all errors vanish. In a uniform arrival order the expected cardinality increment is $(h_n-h_0)/n$, proving the Shapley formula.
\end{proof}

\section{The three-layer threshold}
Fix a concave sequence $h_0,\ldots,h_n$. A restriction is called modular on a layer if it agrees there with a constant plus a sum of individual weights.
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:B}
For $2\le r\le n-2$, some submodular function with these averages is nonmodular on layer $r$ if and only if $c_{r-1}c_rc_{r+1}>0$.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:B}
If $c_t=0$, all slacks with background size $t-1$ vanish. For fixed $i$, the increment of adding $i$ is therefore identical at adjacent backgrounds of sizes $t-1,t$ avoiding $i$. This inclusion graph is connected by single exchanges. Write the common value as $v_i$. Exchanges on each of layers $t-1,t,t+1$ now have difference $v_i-v_j$ whenever both exchanged elements exist. For layer $t-1$ subtract the two increments leading to the union of the exchanged sets. For layer $t+1$ use increments from their intersection. Either description works on layer $t$. Subtracting the weights leaves a constant on each layer.

Conversely start with $f(S)=h_{|S|}$. Perturb only layer $r$ by a small positive multiple of the centred indicator of one particular $r$-set. Only slacks of the three displayed indices can change, so sufficiently small multiples preserve every inequality. The indicator is nonmodular since exchanging a member for a nonmember changes it on the chosen set but has zero effect on another background of the same size, available by the bounds on $r$.
\end{proof}\begin{corollary}\label{cor:extra}
Among submodular functions with prescribed concave size profile and compatible singleton values, the following are equivalent. (i) The function is determined. (ii) Its Shapley vector is determined. (iii) No two neighbouring curvatures are both positive.
\end{corollary}
\begin{proof}\phantomsection\label{pf:cor:extra}
Only necessity remains by Theorem A. Start with
$f(S)=h_{|S|}+\sum_{i\in S}(f(\{i\})-h_1)$, which always realizes the prescribed data. For $c_j,c_{j+1}>0$ and a nonzero zero-sum vector $v$, add the perturbation
\[
 \epsilon\ind_{|S|\ge j+1}\sum_{i\in S}v_i.
\]
It preserves the data and changes only slacks of those two indices, so small positive and negative $\epsilon$ work. At arrival after $j$ predecessors the expected added increment for $i$ is $\epsilon v_i(1-j/(n-1))$. For more predecessors it is $\epsilon v_i$ and for fewer it vanishes. Averaging gives a change $\epsilon v_i(n-1-j)/(n-1)$, proving necessity.
\end{proof}

For example let $n=5$ and take successive increments of $h$ equal to $4,3,2,2,1$. The first two drops are adjacent, so Theorem A alone does not certify rigidity. There is no run of three drops. Every layer is modular, yet the weights can depend on the layer. Increasing one singleton and decreasing another by the same sufficiently small amount preserves submodularity since only the first two slack levels change. The two-element values are untouched.

\section{All possible directions at a fixed profile}
Fix concave averages $h_0,\ldots,h_n$, with $n\ge2$. Call layers $1,\ldots,n-1$ interior. Form a graph on them by joining all distinct interior indices from $\{t-1,t,t+1\}$ whenever $c_t=0$. Mark all interior indices touched by such a triple, even a singleton. Call a component of marked layers a block. Each unmarked layer is free.

\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:C}
The affine hull of the submodular functions with this profile consists of $S\mapsto h_{|S|}$ plus the following independent directions.
\begin{enumerate}
\item Each free layer $r$ carries an arbitrary array of mean zero, supported on that layer.
\item Each block carries a single vector $v$ with $\sum_i v_i=0$. Its perturbation on each layer in the block is $\sum_{i\in S}v_i$, and vanishes elsewhere.
\end{enumerate}
Its dimension is $(n-1)$ times the number of blocks plus $\sum_r(\binom nr-1)$ over free layers.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:C}
Subtract the symmetric function. At every zero slack level, the proof of Theorem B represents the residual on the three layers by common individual weights up to a constant on each layer. Subtract their mean. All layer constants then vanish since the residual layer means are zero. On any interior slice the centred weights are uniquely determined by exchanges, so overlapping triples agree.

Conversely each listed direction has zero slack on every zero level. Even the boundary layers of sizes zero and $n$ agree with the modular formula since the coefficients sum to zero. All other slacks of the symmetric function are strictly positive. Both signs of a sufficiently small multiple of any listed sum therefore remain feasible. Uniqueness on interior slices also gives the dimension.
\end{proof}

\section{The price of individual queries}
Suppose the full values on layers in $J$ are given for free, besides all the means. The worst case ranges over admissible values of these free reports. Let $\mathcal B_0$ consist of the blocks disjoint from $J$ and let $U$ be the free layers outside $J$.

\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:D}
The minimum worst-case number of additional adaptive deterministic coalition queries for either the full Shapley vector or the whole function equals
\[
 (n-1)|\mathcal B_0|+\sum_{r\in U}\left(\binom nr-1\right).
\]
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:D}
On an unknown free layer query all but one value and recover the last from the mean. On an unknown block choose any layer. The linear map from centred weights to its array is injective, so $n-1$ independent evaluation rows exist. Gaussian elimination chooses them in advance. A known layer in a block determines the rest for free.

For the lower bound answer as the symmetric function. If the count is smaller, an unknown block has fewer than $n-1$ queried values or a free layer has at least two unqueried sets. In the former case take a nonzero centred weight vector killed by those evaluations. In the latter put opposite unit perturbations on two unqueried sets.

To see why neither direction is invisible to Shapley attribution, write $g$ for a mean-zero perturbation on just layer $r$. Player $i$ sees $g$ only at predecessor counts $r-1,r$. Its Shapley change is
\[
 \frac1n\left(\binom{n-1}{r-1}^{-1}+\binom{n-1}{r}^{-1}\right)
 \sum_{|S|=r,\ i\in S}g(S).
\]
The two-set direction changes at least one coordinate. For centred modular weights the last sum is $\binom{n-2}{r-1}v_i$, so all layers in a block contribute with the same positive multiplier sign. By Theorem C small opposite perturbations give indistinguishable transcripts with different answers. Adaptivity cannot distinguish them along this transcript.
\end{proof}

For a strictly concave profile with no known interior layers this number is $2^n-n-1$. For a linear profile it is $n-1$. The dimension of the requested answer alone gives no indication of this difference.

\begin{corollary}\label{cor:mono}
For monotone submodular functions and a nondecreasing concave profile the same query formula holds after adjoining to $J$ all layers $t-1,t,\ldots,n$ when $t$ is the first index with $h_t=h_{t-1}$. If there is no such index, no change is needed.
\end{corollary}
\begin{proof}\phantomsection\label{pf:cor:mono}
Concavity and monotonicity make every later mean increment zero. Every corresponding individual increment vanishes by nonnegativity, so each set of size at least $t-1$ has the full-set value. This proves the upper bound. For the lower bound the perturbations used above vanish identically on the fixed tail. Every earlier edge of the symmetric function has strictly positive increment, so both signs of a sufficiently small perturbation still satisfy monotonicity.
\end{proof}
\Needspace{6\baselineskip}\section{Questions}
How many randomized value queries are necessary for coordinatewise Shapley error $\epsilon$ with probability $0.95$ for a fixed normalized monotone profile? Which profiles permit reconstruction from noisy layer means with a stability constant polynomial in the number of players?

\end{document}